\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor}
\definecolor{ink}{gray}{0}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Kevin Cui},pdftitle={Slice rank of sparse progressions via flattening minors}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\sr}{\operatorname{sr}}
\newcommand{\prk}{\operatorname{pr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\codim}{\operatorname{codim}}

\newcommand{\PP}{\mathcal P}
\newcommand{\vv}{\nu^*}

\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}

\begin{document}
\begin{center}
{\LARGE\bfseries Slice rank of sparse progressions\\[3pt] via flattening minors\par}
\vspace{9pt}
{\large Kevin Cui\par}
\end{center}
\begin{abstract}
On a finite abelian group $G$, every tensor supported on ordered four-term arithmetic progressions with nonzero diagonal has slice rank $|G|$ over every field. All off-diagonal entries may be deleted independently. More generally, two injective complementary projections of the support imply a fractional matching lower bound. We use minimal flattening minors to control all one-axis marginals simultaneously under a change of basis. For fixed $k\ge4$ and groups of exponent at least $k$, we also obtain a linear lower bound allowing arbitrary reordering of individual progressions and unrestricted repeated inputs, given positive density along a difference of maximum order. On three-term progressions over a nontrivial finite abelian $p$-group, $p$ odd, in characteristic $p$, varying the diagonal alone realizes every slice rank from that of the indicator to $|G|$. This determines the partition-rank spectrum of longer progressions in groups of exponent three.
\end{abstract}

\section{The four-term threshold}

The slice-rank method bounds a progression-free set by finding a tensor which becomes diagonal on the set. If the tensor vanishes outside the progression relation and is nonzero on the whole diagonal, one can try to lower its rank by changing coefficients, changing the field, or deleting most progressions. For four or more terms none of these choices saves even one slice.

For a field $K$ and finite nonempty sets $X_1,\dots,X_k$, $k\ge2$, write $T\colon\prod_i X_i\to K$. A \emph{slice} is a product of a function of one input with a function of all remaining inputs. The slice rank $\sr_K(T)$ is the fewest slices in a sum representing $T$. The distinguished input may vary. Slicing along any one axis gives $\sr_K(T)\le\min_i |X_i|$.

\begin{thm}\label{thm:ap}
Let $G$ be a finite abelian group, $k\ge4$, and $K$ any field. Suppose $T\colon G^k\to K$ vanishes outside
\[
 (x,x+h,\dots,x+(k-1)h),\qquad x,h\in G.
\]
If $T(x,\dots,x)\ne0$ for every $x$, then $\sr_K(T)=|G|$.
\end{thm}

This threshold is sharp even for groups of odd order. Over $\F_3$, the three-term progression indicator on $\F_3^2$ is
$\prod_{j=1}^2(1-(x_j+y_j+z_j)^2)$. Each monomial has degree zero in the first group or degree at most one in the second or third, since its total degree is at most four. Assign it to one such group and collect equal monomials there. This gives at most $1+3+3=7$ slices, below the ambient nine.

Tao and Sawin proved the sparse statement for $k\ge8$ \cite[Proposition~11]{TS}, and Borst lowered the threshold to seven \cite[Theorems~6--7]{Borst}. Karingula and Lovett \cite[Theorem~3]{KL} proved the four-term result when \emph{all} progression entries are nonzero. Their permutation flattening gives a bound of $|E|/|G|$ for a four-term support $E$, which can be as small as one in Theorem~\ref{thm:ap}. Grenfell \cite[Theorems~11, 13--15 and Corollary~16]{Gr} proved fractional matching bounds for arbitrary deletions at lengths at least five and in many four-term cases. These include characteristic zero, characteristic coprime to $|G|$, positive characteristics at most $19$, and further classes of groups. The table in \cite[Section~7]{Gr} leaves $G=(\Z/23\Z)^3$ in characteristic $23$ undecided. Theorem~\ref{thm:ap} gives $12\,167$ in this case.

\subsection*{The underlying support condition}
Write $E=\supp T$ for the actual nonzero entries. Regard each $e\in E$ as the edge $\{(i,e_i):1\le i\le k\}$. A fractional matching has real weights $\lambda_e\ge0$ with $\sum_{e:e_i=x}\lambda_e\le1$ for every vertex $(i,x)$. Let $\vv(E)$ be its maximum total weight, and let $\tau(E)$ be the minimum number of vertices meeting all edges.

\begin{thm}\label{thm:single}
Suppose $[k]=L\sqcup R$ with both parts nonempty, and the projections of $E$ onto the $L$- and $R$-coordinates are both injective. Then
\[
 \lceil\vv(E)\rceil\ \le\ \sr_K(T)\ \le\ \tau(E).
\]
Moreover, the displayed support minimizes the fractional matching number over all product bases, even after any extension of $K$.
\end{thm}

\begin{proof}[Deduction of Theorem~\ref{thm:ap}]
Take $L=\{1,2\}$ and $R=\{3,\ldots,k\}$. Each part contains two consecutive entries, which recover the common difference by subtraction and hence the entire progression. This remains true with repetitions. The diagonal is a matching of size $|G|$.
\end{proof}

The projections in Theorem~\ref{thm:single} say exactly that the $L$ versus $R$ matrix is a weighted partial permutation. Its row and column labels are tuples. To bound slice rank we have to transfer rank information back to \emph{individual} axes. We do this simultaneously, using minors of several sizes and even of several different flattenings.

Here is the mechanism. A distribution of maximum entropy with prescribed one-axis marginals gives a single ordering of the labels on each axis, even when several blocks share labels. Thresholds in these orders isolate invertible submatrices. Mixing their marginal tuples recovers the prescribed marginals. A triangular change of basis preserves the relevant minors, and convex separation handles an arbitrary change of basis. In characteristic zero the distribution statement for our blocks also follows from earlier work on free supports, as explained in Section~\ref{sec:prior}. In positive characteristic freeness alone fails, and the minor argument bypasses this obstruction.

Sections~4 and~5 treat reordering and the limits of coefficient independence. Section~6 uses a different determinant, of a matrix with linear-form entries, to determine the rank interval on the three-term side of the threshold.

\section{A certificate from minors}\label{sec:cert}

For a finite nonempty support $E$ let $\mathcal M(E)$ be the convex hull of the vectors $(\delta_{e_i})_i$, $e\in E$. Thus its points are the tuples of one-axis marginals of single probability distributions on $E$. For probability vectors $u,v$ of the same length write $u\preceq v$ if, for each $t$, the sum of the $t$ largest entries of $u$ is at most that for $v$. All probabilities and costs are real, regardless of the coefficient field.

\begin{defn}
A tuple $b=(b_i)_i$ of probability vectors is \emph{feasible for $T$} if, for every product basis with support $F$, some $q$ on $F$ satisfies $q_i\preceq b_i$ for all $i$ simultaneously.
\end{defn}

The distribution can depend on the basis. We give a sufficient condition using a single ordering of each $X_i$. For $S\subseteq[k]$, order tuples in $X_S=\prod_{i\in S} X_i$ coordinatewise. For sets $I',I\subseteq X_S$ of equal size, write $I'\le I$ if a bijection $I'\to I$ sends each tuple to one at least as large in this order. This is a partial order, as is seen by summing the ranks of the coordinates.

A minor of a flattening $T_{L|R}$ on rows $I$ and columns $J$ is \emph{minimal} if it is nonzero and there is no other nonzero minor of the same order in that flattening with $I'\le I$ and $J'\le J$. For this minor form the marginal tuple $b(I,J)$ by taking uniform measure on $I$ for the axes in $L$ and on $J$ for the axes in $R$. A nonzero permutation term in the determinant realizes $b(I,J)$ in $\mathcal M(E)$.

\begin{thm}\label{thm:minors}
Fix the orders on the individual axes. Every convex combination of the tuples $b(I,J)$ of minimal minors is feasible for $T$, over any field extension. The orders of the minors and the bipartitions may vary within the combination.
\end{thm}
\begin{proof}
Fix an extension field. First apply invertible lower triangular matrices $H_i$ on the ordered axes. Set $H_S=\bigotimes_{i\in S}H_i$ and $U=(\bigotimes_i H_i)T$. By Cauchy--Binet,
\[
 \det U_{L|R}[I,J]
 =\sum_{I',J'} \det H_L[I,I']\,\det T_{L|R}[I',J']\,\det H_R[J,J'].
\]
A nonzero summand requires both $I'\le I$ and $J'\le J$, by reading off nonzero permutation terms in the two outer determinants. Thus for a minimal minor only $I'=I,J'=J$ can contribute. The two principal minors are invertible by triangularity in lexicographic order. This proves that the same minor stays nonzero. Mixing the distributions from its nonzero permutation terms, one term per chosen minor, gives
\begin{equation}\label{eq:tri}
 b\in\mathcal M(\supp U)\qquad\text{for every such }(H_i).
\end{equation}

Now let $F$ be the support after arbitrary invertible transformations $M_i$. Let $P_i$ be the convex hull of the coordinate permutations of $b_i$. Each $u\in P_i$ satisfies $u\preceq b_i$ since sums of the largest $t$ entries are convex and permutation-invariant. See \cite{MOA} for background. If $\mathcal M(F)$ missed $\prod_i P_i$, strict separation of compact convex sets would give costs $c_i$ with
\begin{equation}\label{eq:sep}
 \mu:=\min_{f\in F}\sum_i c_i(f_i)>
       \sum_i\max_{\pi_i}\sum_x b_i(x)c_i(\pi_i x).
\end{equation}
Order output labels by decreasing cost, leaving the input orders fixed. Factor
$M_i=B_i\Pi_i H_i$ with $B_i$ upper triangular, $\Pi_i$ a permutation matrix and $H_i$ lower triangular, all invertible. Indeed, pivot on the rightmost nonzero entry of the bottom row, clear its left by column operations and its top by row operations, and recurse on the remaining rows and columns.

Apply $B_i^{-1}$ to the outputs. Every surviving entry has total cost at least $\mu$, since upper triangular maps only move labels towards weakly larger costs. Undoing the permutations, every $u\in\supp U$ satisfies $\sum_i c_i(\Pi_i u_i)\ge\mu$, where $\Pi_i$ also denotes the corresponding permutation of labels. Averaging with \eqref{eq:tri} contradicts \eqref{eq:sep}.
\end{proof}

The common order matters. For a $2$ by $2$ matrix of ones, either diagonal entry separately can be made a minimal minor of size one. Mixing them would give uniform marginals, impossible in a basis in which the matrix has a single nonzero entry.

\section{From a prescribed distribution to minors}

On each axis partition the labels into linearly ordered classes. An occupied block is a tuple of classes containing at least one edge of $E$. Order these tuples coordinatewise. Let $D$ be the union of the support in any selection of minimal occupied blocks.

\begin{thm}\label{thm:blocks}
Suppose $D\ne\varnothing$ and that, inside each selected block, the support projects injectively onto both sides of some bipartition. The bipartition may depend on the block. Every $b\in\mathcal M(D)$ is feasible for $T$ over every extension of $K$. Consequently
\[
                    \sr_K(T)\ge \lceil\vv(D)\rceil.
\]
\end{thm}

The one-block case covers Theorem~\ref{thm:single}. At the opposite extreme, singleton classes give a fractional bound from extremal support points. The argument in between needs a common order on labels shared by different blocks.

\begin{proof}
First suppose $b$ comes from a distribution positive on all of $D$. Among distributions on $D$ with these marginals maximize Shannon entropy. The maximizer $w$ is positive, since moving from a boundary point towards a positive feasible law has infinite positive one-sided entropy derivative. The derivative at $w$ vanishes on the kernel of the marginal map. The orthogonal complement of that kernel is the row space, containing the constant vector. Hence
\begin{equation}\label{eq:prod}
                 w(e)=\prod_i a_i(e_i)\qquad(e\in D)
\end{equation}
for positive real functions $a_i$. This step does not require the marginal constraints to be independent.

Refine the order on each axis by decreasing $a_i$ within each class. Work in one selected block with its own cut $L|R$. Put $u(x)=\prod_{i\in L}a_i(x_i)$, $v(y)=\prod_{i\in R}a_i(y_i)$. In the block take the rectangle
\[
                    u(x)\ge s,\qquad v(y)\ge t .
\]
If it contains $r>0$ edges, their occupied rows $I$ and columns $J$ give a nonzero minor of order $r$, since these edges form a weighted permutation matrix.

This minor is minimal in the entire flattening. Indeed, take a nonzero permutation term of any nonzero minor on $I'\le I$, $J'\le J$. Every edge of the term has class tuple at most the chosen block, so minimality of the block puts it in that block. Within the classes the two thresholds are preserved on passing to earlier labels. Thus the term uses $r$ different edges of a rectangle containing exactly $r$ edges. Its row and column sets must be $I,J$.

Integrate $r\,b(I,J)$ over $s,t\ge0$, using the zero vector for empty rectangles, and add over the selected blocks. Each edge contributes its unit marginal tuple with weight
\[
           \int_0^{u(e_L)}\int_0^{v(e_R)}dt\,ds=w(e).
\]
These integrals are finite sums of rectangle areas. The combined coefficients sum to one, and the resulting tuple is $b$. Theorem~\ref{thm:minors} applies. For an arbitrary distribution mix in a vanishing proportion of the uniform law on $D$. There are only finitely many orders, and the union of the corresponding convex hulls of minimal-minor tuples is closed. This proves feasibility in general.

Normalize an optimal fractional matching on $D$ by its mass $\nu=\vv(D)>0$. Each marginal atom is at most $1/\nu$. In every product basis, feasibility gives one distribution $q$ with the same upper bound on all its marginal atoms. Thus $\nu q$ is a fractional matching on that support.

Given a slice decomposition with $r_i$ slices in direction $i$, choose on axis $i$ a basis beginning with a basis of the span of their one-variable factors. Let $J_i$ denote these first indices, so $|J_i|\le r_i$. Every nonzero entry in this product basis meets one of the $J_i$. Therefore
\[
                  1\le\sum_i q_i(J_i)\le \nu^{-1}\sum_i r_i .
\]
This proves the rank bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single}]
The lower bound and the minimum over bases follow by taking one block. Assigning each entry to a vertex covering it gives the upper bound. Empty support is immediate.
\end{proof}

\begin{ex}\label{ex:mixed}
On four axes with labels $0,\ldots,4$, give arbitrary nonzero coefficients to the following thirteen entries and no others.
\[
\begin{array}{c|lllllllll}
 A&0000&0101&1011&1110&0202&1220&2013&2131&2244\\
 B&3322&3433&4344&4422
\end{array}
\]
Take classes $\{0,1,2\}<\{3,4\}$ on the first axis and reverse these classes on the second. Leave each remaining axis in a single class. Both blocks are minimal. Block $A$ uses $12|34$, while $B$ uses $13|24$. No one cut has both projections injective globally. Positions $13$ and $14$ have collisions in $A$, positions $34$ collide in $B$, and no single axis is injective. The support cannot be ordered as an antichain either. In the first four words, fixing the first and third labels, the map from the second to the fourth label is the identity for one pair and a transposition for the other. Both maps would have to reverse the same orders.

A fractional perfect matching gives $3433,4344$ weight $2/3$ each and every other edge $1/3$. Thus the slice rank is five. In fact the matching is unique. Saturation in the first two axes gives weights $t,t$ on $3322,4422$ and $1-t,1-t$ on $3433,4344$. Labels $3,4$ in the last two axes then force $2244,2013,2131$ each to have weight $t$. The first-axis label $2$ gives $3t=1$. Label $2$ on axes three and four forces $0202,1220$ to have weight $1/3$. The first four weights form a two-by-two array with row and column sums $2/3$ and diagonal sum $2/3$, fixing all four. Thus no proper sub-support gives a fractional perfect matching, and there is no integral perfect matching. Four edges can be matched, for example $0101,1220,3433,4344$.

The rank value alone also follows from \cite[Proposition~4]{TS}. In the four orders $01234$, $34012$, $43210$, $43210$ listed from least to greatest, all edges except $1110$ and $4422$ are minimal. The fractional matching on those minimal edges has weight at least $13/3$, forcing an integral cover of size five. What that argument misses is the uniform marginal tuple. No choice of orders has an extremal subset carrying a fractional perfect matching, by uniqueness and failure of the antichain condition. Theorem~\ref{thm:blocks} certifies this tuple in every product basis.
\end{ex}

\begin{rem}[A boundary in characteristic two]
Two-sided injectivity implies \emph{freeness}, meaning distinct edges differ on at least two axes. Freeness alone fails. Over $\F_2$ put $T(x,y,z)=\ind_{x+y+z=0}$ on three copies of $\F_2^2$. Its sixteen edges, weighted $1/4$ each, give $\vv=4$. In $\prod_{j=1}^2(1+x_j+y_j+z_j)$ every monomial misses a variable group. Assigning each to one missing group and summing there gives at most three slices.
\end{rem}

\section{Progressions with unknown order and unrestricted repetitions}

If each progression is reordered separately, neither pair of consecutive inputs need recover the other terms. Even a single repeated input with an arbitrary coefficient can also spoil injectivity. A restriction using a cyclic quotient handles both difficulties.

\begin{thm}\label{thm:unordered}
Let $G$ be a finite abelian group of exponent $m\ge k\ge4$. Suppose that on pairwise distinct inputs every nonzero entry of $T\colon G^k\to K$ can be reordered as an arithmetic progression. Make no assumption on repeated inputs. Let $0<\delta\le1$. If for some $d$ of order $m$ and at least $\delta |G|$ choices of $x$ at least one ordering of the points
\[
                      x,x+d,\ldots,x+(k-1)d
\]
has nonzero coefficient, then
\[
                     \sr_K(T)\ \ge\ \frac{\delta |G|}{4k\,k!}.
\]
If a common ordering works for these choices of $x$, the factor $k!$ may be omitted.
\end{thm}

Thus for fixed $k$, retaining even one arbitrarily chosen ordering of each set of $k$ distinct points in progression forces a positive fraction of the ambient rank. Without a density hypothesis, arbitrary entries on repetitions allow the zero tensor.

\begin{proof}
By pigeonholing, and then making one global permutation of the axes, we can assume the natural order works for at least $\delta|G|/k!$ starts. We lose no factor if the ordering was common. Choose a homomorphism $\pi:G\to\Z/m\Z$ with $\pi(d)=1$. For each prime power exactly dividing $m$ the corresponding primary component of $d$ generates some maximal cyclic factor after projection, since $d$ has order $m$. Scale these projections by units and combine them by the Chinese remainder theorem.

We will take disjoint sets $I_j\subseteq\Z/m\Z$, $0\le j<k$, and use labels
$\ell(x)=L\pi(x)+c$ with $c$ uniform in $\Z/m\Z$. If $m\ge2k$, set
\[
 L=\lfloor m/(2k)\rfloor,\qquad w=L,\qquad
 I_j=jL+\{0,\ldots,w-1\}.
\]
If $k\le m<2k$, set $L=w=1$ and $I_j=\{j\}$. In either case $w/m\ge1/(4k)$, since $\lfloor z\rfloor\ge z/2$ for $z\ge1$. Each chosen start with $\ell(x)\in I_0$ gives a surviving progression after restricting position $j$ to $\ell^{-1}(I_j)$. Some $c$ keeps at least a fraction $w/m$ of our starts. These progressions form a matching since they all have the same difference.

We check that \emph{every} surviving nonzero entry $(x_0,\ldots,x_{k-1})$ is in natural progression order. Its entries are distinct. Let $\sigma$ be a permutation such that $x_{\sigma(i)}$ form a progression. For $m\ge2k$ the labels have representatives $L\sigma(i)+u_i$, $0\le u_i<w$. Their integer second differences vanish modulo $m$ and have absolute value at most $2(k-1)L+2(w-1)<m$. They vanish over the integers. The representatives form an ordinary arithmetic progression of distinct integers, so they are strictly monotone. As the intervals are disjoint and ordered, $\sigma$ is the identity or reversal.

For $k\le m<2k$, the sequence $\sigma(i)$ is a progression modulo $m$, with step $1\le b<m$. If $m\ge k+2$, the intersection of $\{0,\ldots,k-1\}$ with its translate by $b$ has size
\[
             \max(k-b,0)+\max(k-m+b,0)\ge k-1 .
\]
This forces $b=\pm1$ modulo $m$, again giving the two natural orientations. If $m=k$ or $k+1$, the $k$ distinct labels imply that $b$ is a unit modulo $m$. Write $\sigma(i)=a+ib\bmod m$ and $x_{\sigma(i)}=z+ih$. Since $mG=0$, we have $x_j=z+b^{-1}(j-a)h$ in $G$. Thus the entry is ordered in all cases.

Theorem~\ref{thm:single} on the restricted tensor now gives the bound, since restriction cannot increase slice rank.
\end{proof}

\begin{cor}\label{cor:distinct}
Let $p$ be prime with $p\ge k\ge4$, let $n\ge1$, and write $p=ak+r$ with $0\le r<k$. On $G=\F_p^n$, suppose $T$ agrees in support with the ordered progression relation on pairwise distinct inputs. Values elsewhere are arbitrary. Then
\[
                        \sr_K(T)\ge(p^n-r^n)/k .
\]
\end{cor}
\begin{proof}
In each line parallel to the first coordinate take $a$ disjoint consecutive segments of length $k$, always leaving the same $r$ symbols. In the remaining set repeat in the second coordinate and continue. Exactly $r^n$ points are left. Restrict each position to the points occupying that position in the segments. The position sets are disjoint. Hence every surviving entry is an ordered progression, and the segments give a matching.
\end{proof}
For $n\ge1$ this is at least $p^{n-1}$, the bound in \cite[Corollary~4]{KL}, and is strictly larger if $n>1$ and $p>k$, or if $n=1$ and $p\ge2k$.

\section{How much can coefficients matter?}\label{sec:gap}

In an antichain support the slice rank equals the integral cover number, independently of the nonzero coefficients \cite[Proposition~4]{TS}. Does the same hold for a weighted partial permutation flattening? For $|K|>2$, changing coefficients without changing the support can change the answer by a factor approaching $3/2$ as the order grows.

\begin{thm}\label{thm:gap}
For each $n\ge4$ there is a support $E$ on $2n$ axes projecting injectively onto the first and last $n$ axes separately, such that over every field
\[
             \vv(E)=3n/2,\qquad \sr_K(\ind_E)=2n,\qquad \tau(E)=3(n-1).
\]
More precisely, the set of slice ranks of tensors over $K$ with exactly this support is
\[
 \begin{cases}
 \{2n\},&|K|=2,\\
 \{2n,2n+1,\ldots,3(n-1)\},& |K|>2 .
 \end{cases}
\]
\end{thm}

\begin{proof}
Write $A=\Z/3\Z$ for an alphabet, independently of $K$. For $a,b\in A$ let $P_{a,b}$ have nine entries of value one on
\begin{equation}\label{eq:oa}
                 (x,y,x+y+a,x-y+b),\qquad x,y\in A,
\end{equation}
and zero elsewhere. The first and last pairs both run bijectively over $A^2$. View the array as a multilinear form, evaluated by summing its entries against a product of test functions. It vanishes on four copies of the plane
\[
                    H=\{f\in K^A:\ \sum_{x\in A}f(x)=0\}.
\]
Indeed, over $\C$ the nontrivial characters span $H$. For frequencies $s_i\in\{1,-1\}$ modulo three, the product character in \eqref{eq:oa} has frequencies $s_1+s_3+s_4$ and $s_2+s_3-s_4$. One is nonzero, since $s_3=\pm s_4$. Thus the sum vanishes. In the basis $\delta_0-\delta_2,\delta_1-\delta_2$ all sixteen evaluations are integers, hence zero as integers. This proves the assertion over every field.

\smallskip
\noindent\emph{Construction.}
Divide the axes into two sides of size $n$. Each axis has active letters $A$. Select any two axes on each side, ordered within the side by index. For this quartet and each shift $(a,b)$ place $10M$ copies of \eqref{eq:oa}, where $M=3n$. On every unselected axis use a fresh letter specific to that copy, constant across its nine entries. Do this for all quartets and shifts. Each side sees an inactive letter identifying the copy and two active letters identifying the entry, so both projections are injective.

Giving cost $1/4$ to every active vertex covers all edges fractionally, proving $\vv(E)\le3n/2$ by summing the matching constraints. All active vertices have the same degree $\Delta\ge9$ and each inactive vertex has degree nine. Weight $1/\Delta$ on every edge saturates every active vertex and respects all capacities. As each edge has four active vertices, the total is $3n/2$.

All active letters on $n-1$ axes of one side form a cover. Any cover of size less than $3(n-1)$ leaves an uncovered active letter on at least two axes on each side. Choose these axes and letters. Some shift realizes the four letters, and the $10M$ corresponding copies would have to be covered separately on inactive axes. This is impossible. Hence $\tau(E)=3(n-1)$.

\smallskip
\noindent\emph{Forcing simultaneous vanishing.}
Recall that $\sr_K(T)$ is the minimum of $\sum_i\codim W_i$ over subspaces of test functions on which $T$ vanishes on $\prod_i W_i$. In one direction take annihilators of the one-variable factors of a decomposition. In the other choose bases extending bases of the $W_i$. In the dual expansion of $T$, every occupied entry then has at least one coordinate outside the corresponding initial segment, giving the required slices.

Suppose the total codimension is less than $M$. Put $U_i=W_i\cap K^A$, extending active functions by zero, and $c_i=3-\dim U_i\le\codim W_i$. Fix one quartet. Fewer than $M$ of its local arrays can be nonzero on the product of the four $U_i$. Indeed, if $M$ restrictions were nonzero, we could choose four vectors making them all nonzero at once, after scalar extension to an infinite field. The product of the $M$ nonzero multilinear polynomials in the vector coordinates is nonzero. We extend the given spaces as well, preserving their dimensions and the vanishing on their product.

Contract with these four vectors. Blocks using any different quartet disappear since at least one active test vector meets an inactive letter. On the other $2n-4$ axes we are left with a diagonal tensor with at least $M$ nonzero entries, since all inactive letters are fresh. It vanishes on the remaining extended spaces, whose total codimension is less than $M$. This contradicts the diagonal slice-rank theorem, also immediate from Theorem~\ref{thm:single}. In particular any local array repeated identically $M$ times vanishes on the corresponding product of active spaces.

\smallskip
\noindent\emph{Two assignments of coefficients.}
With all entries one, taking $H$ on the active part of each axis and leaving the other letters free gives the upper bound $2n$. We prove that \emph{every} assignment of nonzero coefficients has rank at least $2n$. Otherwise take annihilating spaces of smaller total codimension. On any chosen quartet $i,j$ on the left and $s,t$ on the right, at least one local array vanishes on $U_i\times U_j\times U_s\times U_t$ as just proved. Its invertible nine-by-nine flattening pairs $U_i\otimes U_j$ and $U_s\otimes U_t$ to zero, so
\begin{equation}\label{eq:cost}
             (3-c_i)(3-c_j)+(3-c_s)(3-c_t)\le9 .
\end{equation}
Select the two cheapest axes on each side. If the second cost on the left is at least two, the left spends at least $2(n-1)$. The right spends at most one and has two zero costs. Equation~\eqref{eq:cost} forces the second left cost to be three, already costing at least $3(n-1)\ge2n$. Interchanging sides gives the same conclusion. Otherwise all four chosen costs are at most one, and one must be zero since the total is less than $2n$. The left side of \eqref{eq:cost} is then at least ten, a contradiction.

Finally fix $\lambda\in K\setminus\{0,1\}$. For each quartet and shift keep $M$ copies unchanged. On each of nine further groups of $M$ copies change just one of the nine entries to $\lambda$, once for each location. If the rank were less than $3(n-1)$, simultaneous vanishing followed by subtraction would force every individual active monomial in every shift to vanish on the chosen spaces. The shifts cover $A^4$. Thus on each quartet some $U_i$ must be zero. At least $n-1$ axes on one side must therefore have $c_i=3$, a contradiction. The integral cover supplies the reverse bound.

Move from the all-ones assignment to the latter assignment one entry at a time. Consecutive tensors differ by one slice, so their ranks differ by at most one. The support never changes. Every intermediate integer is attained. Over the two-element field there is only one possible nonzero assignment.
\end{proof}

\section{Three terms and the partition ranks of periodic progressions}\label{sec:pr}

At length three, even the full ordered progression support can admit a wide range of ranks. We first determine that range in the modular setting. We then transfer it to the partition ranks of longer progressions in groups of exponent three.

\subsection*{A determinant criterion for full slice rank}

\begin{lem}\label{lem:mod}
Let $G$ be a finite abelian $p$-group of order $N>1$, and let $\operatorname{char}K=p$. Suppose $T$ on $G^3$ is invariant under simultaneous translation and the matrix $\sum_z T(\cdot,\cdot,z)$ is invertible. Then $\sr_K(T)=N$.
\end{lem}
\begin{proof}
Take independent indeterminates $h_z$ and set
\[
          Q(h)=\det\left(\sum_z T(x,y,z)h_z\right)_{x,y\in G}.
\]
Translation of the indices of $h$ simultaneously permutes rows and columns, so $Q$ is invariant. In $Q^{p-1}$ every nontrivial orbit of monomials has size divisible by $p$ and constant coefficient along the orbit. Its total contribution at the all-ones vector is zero. The only fixed monomial of degree $(p-1)N$ is $\prod_z h_z^{p-1}$, by transitivity. Thus
\[
            [\textstyle\prod_z h_z^{p-1}]Q^{p-1}=Q(\mathbf 1)^{p-1}\ne0.
\]
In particular $Q^{p-1}$ does not belong to the ideal $I=(h_z^p:z\in G)$.

Suppose there were $a,b,c$ slices in the three directions with $a+b+c<N$. Let $J$ be generated by the $c$ linear forms obtained by contracting the third-axis factors against $h$. The first two groups give a matrix of rank at most $a+b$ over the rational function field. The third gives a matrix with entries in $J$. Expanding the determinant by multilinearity in the columns yields $Q\in J^{N-a-b}$, since any choice with more than $a+b$ columns from the first matrix vanishes. Hence $Q^{p-1}\in J^{(p-1)(N-a-b)}\subseteq I$. Indeed the exponent exceeds $(p-1)c$, so every product of that many generators contains the $p$-th power of one of them, which lies in $I$ by Frobenius. This contradiction proves the lemma.
\end{proof}

\begin{thm}\label{thm:spectrum}
Let $G=\prod_{i=1}^r\Z/q_i\Z$, where $r\ge1$ and each $q_i>1$ is a power of the same odd prime $p$, and let $\operatorname{char}K=p$. Write $N=|G|$. Let $A(G)$ consist of triples of digit vectors with $i$-th digits in $\{0,\ldots,q_i-1\}$ summing to $q_i-1$ over the integers in every position. Then the possible slice ranks on the full ordered three-term progression support are precisely
\[
                        \tau(A(G)),\ \tau(A(G))+1,\ \dots,\ N.
\]
The indicator attains the minimum. Changing every diagonal coefficient from $1$ to any common $\beta\in K\setminus\{0,1\}$ attains the maximum.
\end{thm}
\begin{proof}
For the minimum we give the short argument from \cite[Proposition~4]{TS} and \cite[proof of Proposition~4.15]{BCC}. The relation $x-2y+z=0$ can be relabelled as a sum equal to $(q_i-1)_i$ modulo the respective $q_i$, since $2$ is invertible on $G$. Every edge of $A(G)$ is maximal in the product of the three lexicographic orders with larger digits first. Indeed, at the first digit where a dominating edge differed, the new sum would be strictly less than $q_i-1$, impossible. Any weighting nonzero on precisely the entire progression relation therefore has slice rank at least $\tau(A(G))$.

For a coordinate of size $q$ and digits $a,b,c$ the coefficient of $t^{q-1}$ in $(1+t)^{a+b+c}$ indicates $a+b+c\equiv q-1\bmod q$, since $(1+t)^q=1+t^q$ over $K$. Expand the three factors separately. The functions $a\mapsto\binom{a}{j}$, $0\le j<q$, form a basis by unit triangularity, using integer binomial coefficients reduced in $K$. In the product bases the indicator has support exactly $A(G)$. This proves equality at the lower endpoint.

Write $Z$ for the original progression indicator and $D$ for the diagonal indicator. The tensor $Z+(\beta-1)D$ is translation invariant. Its sum along the third axis is the all-ones matrix plus $(\beta-1)$ times the identity. The all-ones matrix squares to zero since $N=0$ in $K$. Lemma~\ref{lem:mod} gives full slice rank. Finally, change the diagonal entries one at a time. The rank changes by at most one at each step and the support is preserved.
\end{proof}

\subsection*{Repeating variables}
In a partition-rank decomposition each term may split the inputs into any two nonempty groups and factor across that split \cite{Naslund}. Write $\prk$ for the minimum length of such a decomposition. Karingula and Lovett \cite[Section~1.3]{KL} ask for the asymptotic minimum partition rank of faithful realizations of progression relations of length at least four. Faithful means that every entry of the relation is nonzero and all other entries are zero. Here we determine the entire range for period three. Every such progression of length at least four repeats an input. This leaves the distinct-input problem open.

\begin{lem}\label{lem:repeat}
If $S$ has order $l\ge2$ and $U(x_1,\dots,x_l,y)=S(x_1,\dots,x_l)\ind_{y=x_1}$, then $\prk U=\prk S$.
\end{lem}
\begin{proof}
We adapt the contraction in \cite[Lemma~11]{Naslund}. For the upper bound attach the equality constraint to the side containing $x_1$. For the lower bound take a decomposition of $U$ of length $r$, with $s$ terms isolating $y$. Choose a vector $h$ annihilating their $y$-factors and having at most $s$ zeros. In row echelon form assign one to all free variables. Contracting against $h$ leaves a decomposition of $h(x_1)S$ of length at most $r-s$, since every remaining split still has two nonempty sides. Multiply on the first axis by the reciprocal where defined and by zero elsewhere. Restore the missing entries with at most $s$ first-axis slices.
\end{proof}

Let $A_n$ be the three-partite support on three copies of $\{0,1,2\}^n$ given by $a+b+c=(2,\ldots,2)$ over the integers. Set
\[
          \gamma=\min_{t>0}(1+t+t^2)t^{-2/3}=2.7551\ldots .
\]

\begin{thm}\label{thm:period}
For $G=\F_3^n$, $n\ge1$, and $k\ge4$, the minimum partition rank over faithful realizations of ordered $k$-term progressions is
\[
 \begin{cases}
       \tau(A_n)=\Theta(\gamma^n/\sqrt n),&\operatorname{char}K=3,\\
       3^n,&\operatorname{char}K\ne3.
 \end{cases}
\]
The indicator attains the minimum. In characteristic three every integer between this minimum and $3^n$ occurs, already by changing only the coefficients on constant progressions. Every such realization has slice rank $3^n$.
\end{thm}
\begin{proof}
Three consecutive entries in $G$ form a progression precisely when their sum is zero. All later entries are copies of the first three, in order. The coefficients on the first three axes are unrestricted nonzero weights on this relation. By Lemma~\ref{lem:repeat}, the required partition rank equals the slice rank of this weighted three-tensor, since every split of three inputs isolates one. The slice-rank assertion for $k\ge4$ is Theorem~\ref{thm:ap}.

For $\operatorname{char} K\ne3$, the minimum $3^n$ matches the upper bound (see also \cite[Theorem~15 and after Corollary~16]{Gr}); we give a self-contained argument via optimal flags. Extend scalars to an algebraic closure $\overline K$ and view the weighted three-tensor $T_3$ as a trilinear form on $(\overline K^G)^3$. If $\sr_{\overline K}(T_3)<N=3^n$, there exist subspaces $U_1,U_2,U_3\subseteq\overline K^G$ with $\sum_i\codim U_i<N$ on whose product $T_3$ vanishes. Extending bases of $U_i$ to bases $(w^{(i)}_1,\dots,w^{(i)}_N)$ gives a support $F=\{(a,b,c):T_3(w^{(1)}_a,w^{(2)}_b,w^{(3)}_c)\ne0\}$ covered by $\sum_i\codim U_i<N$ vertices, so the uniform marginal tuple misses $\mathcal M(F)$. By convex separation, mean-centering, and rescaling, there exist bases and real zero-sum costs $c_i$ on $\{1,\dots,N\}$ with $\min_{f\in F}\sum_i c_i(f_i)\ge1$. Minimize $\sum_{i,a}c_i(a)^2$ over all such bases and zero-sum costs; a minimum exists since there are finitely many subsets $F\subseteq\{1,\dots,N\}^3$ and each constraint set is closed. The zero-sum condition, objective, and constraint depend only on the weighted flags $W_i(t)=\operatorname{span}\{w^{(i)}_a:c_i(a)\le t\}$, as the constraint says $T_3$ vanishes on $\prod_i W_i(t_i)$ whenever $\sum_i t_i<1$. Any two flags $E_\bullet,F_\bullet$ share an adapted basis, built from complements of $(E_{p-1}\cap F_q)+(E_p\cap F_{q-1})$ in $E_p\cap F_q$. Averaging two minimizers in common adapted bases preserves feasibility and strictly lowers $\sum c^2$ unless they coincide, so $(W_1,W_2,W_3)$ is unique. Since $\operatorname{char}K\ne3$, the character group $\widehat G=\operatorname{Hom}(G,\overline K^\times)$ has order $N$ invertible in $\overline K$, and $D_\chi e_x=\chi(x)e_x$ satisfies $T_3(D_\chi e_x,D_\chi e_y,D_\chi e_z)=\chi(x+y+z)T_3(e_x,e_y,e_z)=T_3(e_x,e_y,e_z)$. Thus every $(D_\chi,D_\chi,D_\chi)$ fixes each $W_i(t)$, hence so do the projections $P_x=N^{-1}\sum_{\chi\in\widehat G}\chi(x)^{-1}D_\chi$ (which satisfy $P_x e_y=\delta_{x,y}e_y$). Therefore the standard basis $\{e_x\}$ is adapted to each $W_i$. Averaging the resulting zero-sum costs over the diagonal $(x,x,x)\in\supp T_3$ gives $1\le N^{-1}\sum_{x\in G}\sum_i c_i(x)=0$, a contradiction. Hence $\sr_K(T_3)\ge\sr_{\overline K}(T_3)=3^n$. In characteristic three, Theorem~\ref{thm:spectrum} gives the minimum and the entire interval because $A(G)=A_n$.

To estimate the lower endpoint put $P(t)=1+t+t^2$ and $a_{n,j}=[t^j]P(t)^n$. Every edge has an input of digit sum at most $\lfloor 2n/3\rfloor$, so $\tau(A_n)\le3\sum_{j\le 2n/3}a_{n,j}$. For $n=3s$ we claim $\vv(A_n)\ge a_{n,2s}$. For each $0\le a\le s$, form a three-row array with $a$ copies of each of the three distinct permutations of $(2,0,0)$ and $s-a$ copies of each of the three distinct permutations of $(0,1,1)$. A uniform column permutation gives each row the uniform law on the type with counts $(s+a,2s-2a,a)$. Scaling by its size gives a fractional matching. These types are disjoint and exhaust the words of digit sum $2s$. For other $n$ fix the extra columns to $(2,0,0)$.

For completeness, at $t_0=(\sqrt{33}-1)/8$ the law with masses $t_0^j/P(t_0)$, $0\le j\le2$, has mean $2/3$. If $S_n$ is the sum of $n$ independent such digits, then $a_{n,j}=P(t_0)^nt_0^{-j}\Pr(S_n=j)$. These probabilities are uniformly $O(n^{-1/2})$ and are $\Theta(n^{-1/2})$ at an integral mean. Indeed the centered characteristic function has modulus bounded by $\exp(-c u^2)$ on $[-\pi,\pi]$ for some $c>0$, by positive variance and span one. Fourier inversion gives the upper bound, and at the mean substitution $u=v/\sqrt n$ gives a positive Gaussian integral in the limit by dominated convergence. Summing the upper estimate geometrically since $t_0<1$ and using the central lower estimate for $3\lfloor n/3\rfloor$ proves the assertion.
\end{proof}

The exponential rate in the three-term calculation is classical \cite[Proposition~9]{TS}. See also \cite{KSS} and the sharper coefficient estimates in \cite{Jiang}. The matching used above is fractional. It makes no claim about finding an integral induced matching of comparable size.

\section{Tensor powers and prior results}\label{sec:prior}

For the single-cut setting there is also a direct formula for powers. Write $T^{\boxtimes m}$ for the tensor power grouped into $k$ axes of words. For a probability vector $p$ write $H(p)=-\sum_x p(x)\log p(x)$, using natural logarithms and $0\log0=0$.

\begin{cor}\label{cor:entropy}
Under the hypotheses of Theorem~\ref{thm:single}, for $T\ne0$,
\[
 \lim_{m\to\infty}\sr_K(T^{\boxtimes m})^{1/m}
   =\exp\left(\max_{p\in\PP(E)}\min_i H(p_i)\right),
\]
where $\PP(E)$ is the probability simplex on $E$.
\end{cor}
\begin{proof}
There are at most $(m+1)^{|E|}$ joint empirical laws of $m$ edges. For each such type $p$ the number of axis-$i$ words of type $p_i$ is
$D_i=m!/\prod_x(mp_i(x))!$, with $\log D_i=mH(p_i)+O_{|X_i|}(\log(m+1))$
uniformly by Stirling's formula. Splitting the tensor as a sum by joint type and slicing each summand along its smallest type class gives the upper bound.

Conversely, approximate a maximizing law at every $m$ by a joint type, for example by rounding counts down and distributing the shortfall to the largest fractional remainders. The uniform law on sequences of this type has uniform marginals on the corresponding axis type classes by permutation symmetry. Multiplying it by $\min_iD_i$ gives a fractional matching of the \emph{whole} power's support. Both original projections remain injective on words. Apply Theorem~\ref{thm:single} and continuity of entropy.
\end{proof}

\paragraph{What is already implied by characteristic-zero results?}
For a free support over $\C$, every tuple of marginals, sorted separately, lies in the moment polytope. The support in any other product basis realizes a tuple majorized by it. These are the two inclusions underlying Strassen's Satz~11 \cite[pp.~25--26, (59), (61), (68)]{Str}. See also the proofs of Theorems~3.34 and~4.20 in \cite{CVZ}. Equivalently, for prescribed marginals $b$, apply \cite[Theorem~I.3]{SDW} to the nonnegative convex symmetric function
\[
       z\longmapsto\max\bigl(0,\ \max_{i,t}\{M_t(z_i)-M_t(b_i)\}\bigr),
\]
where $M_t$ sums the $t$ largest entries. Its moment-polytope minimum is zero, so its minimum on every support polytope is zero. For any fixed tensor and basis change in characteristic zero the finitely generated field of coefficients embeds into $\C$, preserving both supports. This also covers all selected blocks in Theorem~\ref{thm:blocks} in characteristic zero. To see this let $S$ be $T$ restricted to $D$, extended by zero. Different edges within one selected block differ on each side of its cut. Different selected blocks have incomparable class tuples. Thus $S$ has free support.

To transfer feasibility from $S$ to $T$, order inputs by classes and argue by \eqref{eq:sep}. In the factorization there, let $A_i$ be the block diagonal part of $H_i$ for the classes. Every $A_i$ is invertible. On each selected block, $\bigotimes_i H_i$ applied to $T$ agrees with $\bigotimes_i A_i$ applied to $S$, by minimality. The latter tensor is zero elsewhere. By feasibility for $S$ its support carries a distribution with marginals majorized by $b_i$. The average permuted cost is at least $\mu$ and at most the right hand side of \eqref{eq:sep}, a contradiction. Here we use the standard equivalence of majorization with membership in the permutation convex hull \cite{MOA}.

\paragraph{What does the minor argument add?}
Over any field the flag inclusion of \cite[Proposition~2.16]{CVZ} covers supports that can be ordered as antichains. Indeed order the new labels by decreasing cost in \eqref{eq:sep} and use flags of tail spans of the dual bases. A coordinatewise permutation takes the old extremal edges into the downward closure of the new support. Each such edge has cost at least $\mu$, contradicting \eqref{eq:sep} by averaging for an antichain. Theorem~\ref{thm:minors} uses minors of all orders. It gives Theorem~\ref{thm:blocks} for supports that need not be antichains, uniformly in the characteristic and the dimensions.

Over perfect fields, the minimum over bases of the fractional matching number equals Derksen's $G$-stable rank at unit costs \cite[Corollary~4.2 and Theorem~4.4]{Der}. Barez \cite[Theorem~B]{Bar} gives general asymptotic rates involving optimization over bases. Yan and Gan \cite[Theorem~1.1]{YG} obtain a common majorization target from simultaneous feasibility of entropy and cost constraints across bases. In Theorem~\ref{thm:blocks}, \emph{every} distribution on the specified part of a single support supplies a target. The proof needs no general product theorem, invariant-theoretic lifting, or assumption of an infinite ground field.

\paragraph{Questions.}
How large can $\tau(E)/\sr_K(T)$ be for supports with two injective complementary projections? Theorem~\ref{thm:gap} gives ratios tending to $3/2$. For prime $p\ge5$ and $\operatorname{char}K=p$, can one obtain linear partition-rank bounds uniformly over all faithful nonzero weightings of ordered four-term progressions in $\F_p^n$ as $n$ grows? Theorem~\ref{thm:period} uses a repetition special to period three. Because partition rank allows balanced two-versus-two terms that defeat the flattening-minor method, a companion preprint \cite{CuiPR} treats the partition-rank setting separately: it proves partition rank $p^n$ over every field for the four-term indicator in $\F_p^n$ ($p\ge5$) and for arbitrary faithful weightings when $1\le n\le5$, leaving arbitrary faithful weightings in unbounded dimension open in matching characteristic.

\section*{Disclosure of AI assistance}
OpenAI Codex was used extensively in developing the arguments and examples, preparing and checking computational tests, identifying and comparing references, and drafting and revising the manuscript. The finite computations are consistency checks. All proofs in the text are independent of their outputs.

\end{document}